\documentclass[11pt,reqno]{amsart}
\usepackage{amssymb}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\title[Long backward arcs in tournaments]{Long backward arcs and\\ decreasing reversals in tournaments}
\author{Nazeeh Abdul-Hadi}
\date{December 12, 2026}

\begin{document}
\raggedbottom
\begin{abstract}
If deleting $k$ vertices of a strong tournament of order $n\ge3$
leaves a transitive tournament on more than $294912 k(\log(5k))^{1/2}$
vertices, reversing one arc strictly decreases the total number
of simple directed cycles, counted up to rotation. The incidences
of the deleted vertices are arbitrary. In particular a strong counterexample
with feedback vertex number $k$ has order $O(k(\log(2k))^{1/2})$.
The proof transfers simple paths between nested sets of arcs,
then moves a segment of a cycle to reinsert one long arc.
The general tournament problem remains open.
\end{abstract}
\maketitle
\section{Choice of an arc}
A cycle in a tournament is simple and directed, has length at least
three, and is counted up to cyclic rotation. Descent means that
reversing one arc strictly reduces the total over all lengths.
The tournament case of \'Ad\'am's question
\cite{Adam,Garden,Reid} asks whether descent is always possible
when at least one cycle is present. The counterexamples for
oriented graphs in \cite{Thomassen} have nonadjacent pairs.
It suffices to consider strong tournaments. Indeed the arcs
between distinct strong components are uniform and the components
are linearly ordered. Reversing an arc inside one component
does not affect any cycle outside it.

Let $T$ be strong of order $n=m+k\ge3$. Suppose deleting $k$
vertices leaves a transitive subtournament of order $m\ge1$.
Write the remaining vertices in forward order as $v_1,\ldots,v_m$.
Call them letters, and call the deleted vertices pivots. Necessarily $k\ge1$.
Give a letter $v_i$ coordinate $p(v_i)=i-1/2$ and a pivot $x$
coordinate $p(x)=|\{i:v_i\to x\}|$. For distinct vertices $i,j$ put
\[
 J(i,j)=\{v:v\text{ is a letter and }i\to v\to j\}.
\]
Then
\begin{equation}\label{eq:rank}
 |J(i,j)|\ge p(j)-p(i)-1.
\end{equation}
Indeed subtract the number of letters beating $i$ from the
number beating $j$, and exclude $i$ itself if it is a letter.
The number beating a vertex is its coordinate for a pivot,
and its coordinate minus $1/2$ for a letter.

An earlier counting argument \cite[Theorem 12.1]{Dense} gives
$m\le8k^2-7k+1$ in a strong tournament without descent.
Moving subsets of letters \cite[Theorem 1.1]{Chain} improves
that estimate when most backward incidences with the chain
are local. We impose no bound on those distances. Instead,
we choose an arc near a cut, with a penalty for distance from
the cut. Even a very weak polynomial bound on the cost of
reinserting this arc will suffice, because the comparison of
paths can be iterated.

\begin{theorem}\label{th:jump}
Take any cut $t$ distinct from every coordinate with vertices
on both sides. Choose a backward arc $f=x\to w$ maximizing
\[
 p(i)-p(j)-\tfrac14\max(|p(i)-t|,|p(j)-t|)
 \qquad(i\to j).
\]
Here a backward arc $i\to j$ has positive span $p(i)-p(j)$.
Write $d=p(x)-p(w)$, $D_i=|p(i)-t|$ and
$K=|\{i:i\text{ is a pivot and }D_i\le32d\}|$.
For $N=\min(n,5K)$, if
\begin{equation}\label{eq:large}
 d\ge768K\sqrt{\log N}
\end{equation}
then $T$ has descent. Logarithms are natural.
\end{theorem}

\begin{corollary}\label{cor:global}
Without descent we have
$m\le294912 k\sqrt{\log(\min(n,5k))}$.
\end{corollary}
\begin{proof}
Suppose instead that $m$ is larger.
Take a cut in $(m/10,9m/10)$ for which
\[
 |\{x:x\text{ is a pivot and }|p(x)-t|\le s\}|
 \le12ks/m\qquad (s>0).
\]
To see existence, cover the exceptional points by intervals
centered at them with radii $s$ containing more than $12ks/m$
pivots. There is slack to use open intervals. In any finite
subcollection select disjoint intervals greedily in decreasing
length. Their triples cover the subcollection, and the sum of
their radii is at most $m/12$. By compact approximation the
exceptional measure is at most $m/2$. Avoid all coordinates.
The size assumption puts letters on both sides.
At $s=32d$ we get $K\le384kd/m$. This gives
\eqref{eq:large}, proving descent by Theorem~\ref{th:jump}.
\end{proof}

Fix the cut and arc in Theorem~\ref{th:jump}. The maximum is
positive since strong connectivity gives a backward crossing of $t$. Hence
$D_x,D_w<4d$ and $K\ge1$ since every backward arc touches a pivot.
In particular $N\ge3$.
Any backward arc of span $l$ incident with a vertex $i$ of
$D_i\le rd$ satisfies
\begin{equation}\label{eq:cone}
 l\le d+(rd+l)/4,\qquad l\le (4+r)d/3.
\end{equation}
Let $\Lambda$ be the letters with $D_i\le19d$.
Call the $K$ pivots with $D_i\le32d$ near and all others far.
For the rest of the proof assume \eqref{eq:large}.

\section{Bridges and their positions}
\begin{lemma}\label{lem:span}
If $p(i)\le a<b\le p(j)$, where $[a,b]\subseteq[t-7d,t+7d]$
and $a,b\in[0,m]$, then
\[
 |J(i,j)\cap\Lambda|\ge b-a-1 .
\]
\end{lemma}
\begin{proof}
Let $h$ be the number of letters to the left of $\Lambda$,
that is, of coordinate $<t-19d$. For $D_i\le13d$,
\eqref{eq:cone} bounds any incident backward span by $17d/3$.
Hence precisely $p(i)-h$ letters of $\Lambda$ beat $i$ if
$i$ is a pivot and $p(i)-1/2-h$ if it is a letter. The
same holds for $j$. For $p(i)<t-13d$, \eqref{eq:cone} shows
that all letters beating $i$ have coordinate below $t-7d$, since $(2\cdot13-4)/3>7$.
For $p(j)>t+13d$ all letters of coordinate at most $t+7d$
beat $j$. Thus using the half-integer spacing, at most
$a+1/2-h$ members of $\Lambda$ either beat $i$ or equal $i$,
and at least $b-1/2-h$ members beat $j$. Subtract.
\end{proof}

In a true cycle, between each pivot and the next is a gap
containing a possibly empty increasing word of letters. There
is at least one pivot. Also consider an arc $e=y\to z$ backward
in the coordinate order and a simple directed path from $y$ to $z$,
including possibly just the arc itself. Close the path by a formal
step $z\to y$ to obtain an input at $e$. Let $L_e$ count true
cycles using $e$ and $Q_e$ count these inputs. Apart from the
direct input, each gives precisely one cycle created by the
reversal, with rotation fixed by the mark. Thus absence of descent
at $e$ implies
\begin{equation}\label{eq:nod}
 L_e<Q_e.
\end{equation}
For inputs used below both ends of the formal step have $D_i\le7d$.
An input again has at least one pivot and all its gaps are increasing.
There is no candidate from $J(z,y)$ in the gap of the formal step.
That gap is empty if both ends are pivots. If it ends in $z$
the candidates follow $z$ in the chain, and if it starts with
$y$ they precede $y$.

\begin{lemma}\label{lem:gaps}
At most $4K$ gaps meet $\Lambda$ in any true cycle or any of
these inputs. At most $8K$ letters of $\Lambda$ are first or last
in their gaps.
\end{lemma}
\begin{proof}
At most $2K$ gaps have an endpoint among the indicated $K$ pivots.
For any other gap meeting $\Lambda$ the first pivot must be
to the left of $t$ and the last to the right. Indeed a pivot
of distance more than $32d$ on the right cannot beat a first
letter of coordinate $\le t+19d$, by \eqref{eq:cone} applied
at that pivot. In fact, for $D>32d$ we have
$D-19d>(4d+D)/3$. The other end is similar. The formal gap, if
present, has a near pivot endpoint. Each gap counted in the
second group accounts for a forward crossing of $t$. Their total
number is at most the number of backward crossings, since crossings
balance even with the formal step. Every backward crossing touches
one of the $K$ pivots. In fact its span $l$ satisfies
$3l/4\le d$ by the maximizing choice. The formal step goes in
increasing order. This proves both claims.
\end{proof}

For inversion we use a slightly stronger formulation of the
gap count. Fix the cyclic order of pivots, taking a gap to be
named by its first pivot. List all gaps with a near pivot
at an end and all gaps from a far left pivot to a far right pivot.
Here near means distance at most $32d$. This list depends only
on the pivot order. By the preceding proof it has at most $4K$
members and includes every gap meeting $\Lambda$.

When moving one or more letters of $\Lambda$ into a new position,
we only use letters that were unused or were neither first nor
last in their gaps. Remove each of them from its old position
if present. All remaining gap words are increasing with their
original first and last letters if nonempty. This also works
for simultaneous removals in one gap. Once the original cyclic
order with these letters deleted is known, each moved letter costs
at most $1+4K$ choices in the inverse. It was unused or lay in
a listed gap, and the order of all letters restored to one gap
is forced. We always exclude the named vertices at the cuts
and joins from the letters moved.

\section{Transfers between nested intervals}
Put $A=p(w)$, $B=p(x)=A+d$ and
\[
 H=24K,\qquad M=\lfloor d/(12H)\rfloor.
\]
For integers $0\le j\le M$ let $F_j$ contain the backward arcs $y\to z$
whose coordinate interval $[p(z),p(y)]$ contains at least one of
\begin{equation}\label{eq:windows}
 [A+jH,A+d/3-jH],\qquad [B-d/3+jH,B-jH].
\end{equation}
Write $L_j=\sum_{e\in F_j}L_e$. These sets are nested in
increasing order and include $f$. Their arcs have span at least
$d/6$. Both ends have distance at most $7d$ from the cut.
Indeed such an interval meets $[A,B]$, so for span $l$ the
larger endpoint distance is at most $4d+l$. Maximality gives
$l\le d+(4d+l)/4$, as required.

\begin{lemma}\label{lem:transfer}
Suppose no arc of $F_M$ gives descent. For $0\le j<M$,
\[
 L_j\le\exp(-d/(154K))L_{j+1}.
\]
\end{lemma}
\begin{proof}
Take an input at $e=y\to z\in F_j$, with path
$y\to u\ \cdots\ v\to z$.
On the direct path take $u=z$, $v=y$.
Call the input good when
\[
 p(u)\ge p(z)+H,\qquad p(v)\le p(y)-H.
\]
All other inputs are called bad.
For a good input, move distinct letters
$a\in J(z,u)\cap\Lambda$, $b\in J(v,y)\cap\Lambda$ to give
the true cycle
\[
 y\to z\to a\to u\ \cdots\ v\to b\to y.
\]
This includes $u=v$. Lemma~\ref{lem:span} applies on the two
subintervals of length $H$ next to the ends of $[p(z),p(y)]$.
After excluding the four named vertices, the other selected
letter if necessary, and all first and last letters, each
choice has at least $H-1-5-8K\ge10K$ possibilities.
The output and $e$ specify both letters by adjacency to $e$.
Removing them and undoing the change of endpoints determines
the old input up to their former positions. The cost is at most
$(1+4K)^2\le25K^2$. Hence at each $e$ the number of good inputs
is at most $L_e/4$.

For a bad input keep one of its actual steps as a mark.
If the first inequality fails keep $e'=y\to u$.
Otherwise keep $e'=v\to z$. In either case $e'\in F_{j+1}$,
since shortening the interval by at most $H$ on the indicated
side still covers the next smaller interval. This includes
$e'=e$ on the direct input. The point of retaining this
step is that we can now count against losses on the next set.

Move any nonempty subset of the eligible letters of
$J(z,y)\cap\Lambda$ into the formal step in increasing order,
protecting $y,z,u,v$. There are at least
\[
 d/6-1-8K-4\ge d/7
\]
eligible letters by Lemma~\ref{lem:span} and \eqref{eq:large}.
As the formal gap contained none of them, the result is
a true cycle with its marked step intact, even for the direct
input. Give a move of $b'$ letters weight $[2(1+4K)]^{-b'}$.
The supply per input is at least
\[
 \left(1+\frac1{2(1+4K)}\right)^{d/7}-1
 \ge \exp(d/(77K))-1,
\]
using $\log(1+s)\ge s/(1+s)$ for $s>0$.

Fix an output cycle with its marked occurrence of $e'$.
Given $b'$ and the choice of first or last step for the mark,
the inserted word and both ends of the old formal step are
known. For the first step read $b'$ letters immediately before
its tail, and for the last read $b'$ letters after its head.
The next vertex in the respective direction is the other end
of the old formal step. Collapsing the word gives the old pivot
order. The inverse cost for all restored positions is at most
$(1+4K)^{b'}$. Thus the total weight arriving per marked output
is at most $2\sum_{b'\ge1}2^{-b'}=2$, even after summing over
the old arc $e$.

By \eqref{eq:nod}, with $r=d/(154K)$ we obtain
\[
 L_j\le\sum_{e\in F_j}Q_e
 \le L_j/4+\frac{2L_{j+1}}{\exp(2r)-1}.
\]
Since $r\ge768/154$, we have
$\exp(r)-\exp(-r)\ge8/3$, proving the lemma.
\end{proof}

\section{Reinserting an arc}
Let $\mathcal Z$ be the set of all true cycles that contain $x$
or $w$, or use any arc of $F_M$. Write $Z=|\mathcal Z|$.
Strong connectivity gives $Z>0$. Each arc in $F_M$ touches a
near pivot. There are at most $2K$ such arc occurrences per cycle,
so $L_M\le NZ$.

\begin{lemma}\label{lem:lower}
\[
 Z\le L_0+(3N^2+N^4)L_f\le2N^4 L_0.
\]
\end{lemma}
\begin{proof}
Cycles containing a member of $F_0$ are covered by $L_0$.
Take a remaining cycle of $\mathcal Z$. If it contains $x$,
its successor $u$ has $p(u)>B-d/3$. If it contains $w$,
its predecessor $v$ has $p(v)<A+d/3$.

When only $x$ occurs, replace $x\to u$ by $x\to w\to a\to u$,
choosing $a\in J(w,u)\cap\Lambda$. When only $w$ occurs,
replace $v\to w$ by $v\to b\to x\to w$ with
$b\in J(v,x)\cap\Lambda$.

When both occur, the cycle is
\[
 x\to u\ \cdots\ v\to w\ \cdots\ x.
\]
The vertices $u,v$ are distinct by their coordinates. Put
$c=(A+B)/2$. On the path from $w$ back to $x$ choose a step
$s\to h$ with $p(s)\le c<p(h)$. This includes the possibilities
$s=w$ or $h=x$. Take distinct letters
\[
 a\in J(s,u)\cap\Lambda,\qquad b\in J(v,h)\cap\Lambda .
\]
Move the whole segment from $u$ through $v$ to this step,
giving the cycle
\[
 x\to w\ \cdots\ s\to a\to u\ \cdots\ v\to b\to h\ \cdots\ x.
\]

When neither occurs, the cycle uses an arc in $F_M$.
Its interval covers one of the intervals in \eqref{eq:windows}
for $j=M$. The cycle therefore also has a step $s\to h$
crossing the midpoint $c'$ of that interval in the increasing
direction, $p(s)\le c'<p(h)$. Replace that step by
\[
 s\to a\to x\to w\to b\to h
\]
with distinct $a\in J(s,x)\cap\Lambda$ and
$b\in J(w,h)\cap\Lambda$.

Every requested bridge has at least $d/6-1$ choices before
exclusions by Lemma~\ref{lem:span}. With both ends present use
the intervals $[c,B-d/3]$ and $[A+d/3,c]$. With neither end
use $[c',B]$ and $[A,c']$, as $c'=A+d/6$ or $B-d/6$.
The one-end cases have even longer intervals in $[A,B]$.
At most $8K+7$ letters are excluded, so the choices exist.
Fix any deterministic rule for making them. The cuts have
their specified ends intact after the initial removals and
each result is a single simple true cycle containing $f$.

For an inverse in a one-end or neither-end case, the inserted
letters are fixed by their positions next to $f$. Delete them
and the added endpoints, restoring the old step. Then specify
whether each letter was unused or in which original gap it
belonged. There are at most $\min(n,1+4K)\le N$ choices
per letter by the list of gaps in Section~2 and $k+1\le n$.

For the two-end case, both consecutive triples with centers
$a,b$ run from coordinate at most $c$ to coordinate greater than
$c$. Each contains a forward crossing of $c$, putting equality
on the lower side. There are at most $2K$ forward crossings
since each backward crossing touches a near pivot. Indeed its
coordinate interval meets $[A,B]$, and the same endpoint bound
as for $F_j$ applies. Thus each center has at most
$\min(n,4K)\le N$ possible positions. Their neighbors determine
the segment and the cut. One can undo the change before
restoring the old locations of the two letters in at most $N^2$
ways. The cyclic order of the pivots before those restorations
is already known. The step $f$ roots the output, and no rotation
factor is needed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:jump}]
If no arc of $F_M$ gives descent, Lemma~\ref{lem:transfer} applies
$M$ times. We have $M\ge d/(576K)$ by \eqref{eq:large}, so
\[
 L_0\le \exp\left(-\frac{d^2}{576\cdot154K^2}\right)L_M
 \le N^{-6}L_M.
\]
Lemma~\ref{lem:lower} gives
$Z\le 2N^4 L_0\le (2/N)Z$, a contradiction.
Thus a reversal in $F_M$ suffices.
\end{proof}

\section{Prime examples}
A module is a set of vertices which every outside vertex
either beats or loses to in full. A tournament is prime if
every proper module has at most one vertex.

\begin{proposition}\label{prop:prime}
For all sufficiently large positive integers $s$ there
is a strong prime tournament with a unique minimum deletion
of $k=2s^2$ vertices leaving a chain of length $m=2s^3$.
Every arc has a parallel two-step path and the minimum
semidegree tends to infinity. Corollary~\ref{cor:global}
gives descent, whereas both the earlier quadratic bound
and the radius bound on this deletion are inconclusive.
\end{proposition}
\begin{proof}
Use one alternating block from the construction
in \cite[Section 6]{Chain}, with new parameters. The pivots induce a prime tournament
with two prescribed classes of equal size, minimum semidegree
at least $3k/8$, minimum semidegree within each class at least
$k/8$, and a parallel two-step path for each arc. For completeness
a uniform random orientation has these properties with probability
tending to one. For modules the failure probability is at most
\[
 \sum_{i=2}^{k-1}\binom ki 2^{-(i-1)(k-i)}=o(1).
\]
For $3\le i\le k-2$ the exponent in the denominator is at least
$2(k-3)$, and the two end terms tend to zero. For the parallel
paths the failure bound is $\binom k2(3/4)^{k-2}$. For a degree
$Y$ from $l$ independent trials the probability that $Y<z$
is at most $2^z(3/4)^l$, by taking the expectation of $2^{-Y}$.
Apply this with $(l,z)=(k-1,3k/8)$ and $(k/2-1,k/8)$ and sum
over vertices and directions.

Let each pivot of the first class beat precisely the odd-indexed
letters of the chain and each of the second class precisely the
even-indexed letters. The pivot tournament is strong by its
degree bound, since the smaller of two end components would
give a smaller semidegree by averaging. Each chain letter has
$k/2$ pivot neighbors each way. A mixed arc uses an intermediate
pivot in the same class as its pivot endpoint. Consecutive chain
letters have a parallel path via a pivot and other pairs use
an intervening letter.

Two pivots in a module force all pivots by primeness on that
set, then all letters by their mixed incidences. Two letters
force all intervening letters and hence two consecutive letters.
These force all pivots. A pair of one pivot and one letter is
distinguished by an in- or out-neighbor of the pivot in its class.
This proves primeness.

Every retained pivot makes triangles with at least $m/2-1$
disjoint pairs of consecutive letters. Since $m/2-1>k$, no such
pivot can survive a deletion of at most $k$ vertices leaving a
transitive tournament. This proves uniqueness.
All pivot coordinates are $m/2$. The maximum distance from a
pivot to a letter joined to it by a backward arc is $(m-1)/2$
in the first class and $(m-3)/2$ in the second. Thus the total
radius is $W=k(m-2)/2$. We have $m/k^2\to0$ and
$m/\sqrt{kW}\to0$, so the earlier numerical bounds in \cite{Dense,Chain}
$m\le8k^2-7k+1$ and $m\le65536\sqrt{kW}$ both hold.
But $m/(k\sqrt{\log(5k)})\to\infty$, as required.
\end{proof}

\section{What the selection rule guarantees}
Under the size hypothesis the proof gives a reversal in $F_M$.
Neither the full assertion for tournaments nor a rule of
always reversing $f$ follows. For instance, without the size
hypothesis, consider the following tournament on $0,\ldots,7$,
where bit $j$ of row $i$ specifies $i\to j$. Its rows are
\[
 182,\quad32,\quad58,\quad115,\quad194,\quad208,\quad7,\quad78 .
\]
It is strong and prime. The chain $(7,6,2,1)$ has maximum
size. The coordinates in label order are
\[
 (1,7/2,5/2,2,1,2,3/2,1/2).
\]
At $t=7/4$ the unique maximum is $21/16$, attained at
$2\to4$. Its reversal raises the count from $210$ to $211$.
Reversing $1\to5$ lowers the count to $96$.
These small assertions can be checked by testing every subset
for the module condition and for transitivity, then listing
cycles starting at their minimum label. The ancillary file
\texttt{interval-choice.txt} gives the totals for all 28 reversals.
For a second check it suffices to start at each vertex $i$ and
count paths by visited set and last vertex, appending any unused
out-neighbor. Subtract the return count and one from the
forward count to get the change on an arc from $i$.

For a larger comparison take the two prime examples of
\cite[Section 16]{Dense}, with labels starting at zero.
Choose the lexicographically first longest chain, and among
midpoints of consecutive distinct coordinates minimize
\[
 \max_{s>0}\frac{|\{i:i\text{ is a pivot and }D_i\le s\}|}{s}.
\]
Break ties by the smaller cut and then choose the
lexicographically first maximizing arc. Neither example
meets \eqref{eq:large}. The table gives the number of
decreasing reversals in $F_0$ and the change in the total
upon reversing $f$.
\[
\begin{array}{c|c|c|c|c|r}
 n&t&f&d&\text{decreasing}&\text{change}\\\hline
 18 &2&2\to3&17/2&8/9&-57\,948\,521\\
 27 &9&2\to3&25/2&11/13&-35\,847\,120\,112\,011
\end{array}
\]
The choice of chain matters. For the first example take
$(0,4,6,9,12,15)$ and $t=3/4$. The two maximizers
$2\to0$ and $16\to0$ give respectively $188\,917\,865$ and
$138\,843\,073$ cycles after reversal, from $188\,912\,652$.
The tests use the recorded reversal counts for these two
examples. None of the estimates in the proof depend on
the computations.

\section{The remaining case}
The feedback vertex number is the least size of a deletion
leaving a transitive tournament. We can also phrase the
restriction in terms of disjoint triangles.

\begin{corollary}\label{cor:triangles}
If a strong tournament of order $n\ge3$ has no descent, every
inclusion-maximal family of vertex-disjoint directed triangles
has size at least
\[
 \frac{n}{3(1+294912\sqrt{\log n})}.
\]
\end{corollary}
\begin{proof}
If the family has size $q$, the remaining $n-3q$ vertices
induce a transitive tournament. Indeed an arc $i\to j$ followed
by $j\to h$ must imply $i\to h$ in the absence of a directed
triangle. The assertion follows from Corollary~\ref{cor:global}
with $k=3q$, or directly if no vertex remains.
\end{proof}

This leaves tournaments in which every transitive subtournament
omits a positive fraction of the vertices. The restriction
to $o(n^2)$ backward arcs in a suitable order for a growing
family of counterexamples \cite[Theorem 11.1]{Dense} does not
by itself give a deletion of $o(n)$ vertices. For instance,
take disjoint directed triangles with all arcs between triangles
pointing forward in a linear order. There is just one backward
arc per triangle in a suitable order, yet at least one vertex
must be deleted in each. These particular tournaments have
descent inside any triangle.

\end{document}